\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{tikz,fancyhdr}
\definecolor{navy}{RGB}{27,56,92}
\definecolor{sea}{RGB}{0,113,107}
\usepackage[colorlinks,linkcolor=navy,citecolor=sea,urlcolor=navy]{hyperref}
\hypersetup{pdftitle={Optimal Conversion of Quantum Purifications and the Fidelity-Induced T-Metric},pdfauthor={Yangcheng Li},pdfdisplaydoctitle=true}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\D}{\mathcal D}
\newcommand{\F}{\mathcal F}
\newcommand{\dt}{d_{\mathrm{tr}}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\loss}{\ell}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\pr}[1]{\ket{#1}\!\bra{#1}}
\title{\vspace{-1.6em}\bfseries Optimal Conversion of Quantum Purifications\\[.15em] and the Fidelity-Induced \(\boldsymbol{T}\)-Metric}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{\small }
\begin{document}
\maketitle\thispagestyle{plain}\vspace{-1.15em}
\begin{abstract}
Given two purifications, how closely can a channel acting on the purifying system alone reproduce the second from the first? We allow mixed outputs and minimize trace distance to the pure target. For retained marginals $\rho$ and $\sigma$, the optimum is the maximum of $F(\sigma,\tau)-F(\rho,\tau)$ over states $\tau$, with $F$ the squared fidelity. The formula extends to a fixed output weight $0<a\le1$. The larger of the two directed errors is the $T$-metric of Ma, Zhang and Chen. This interpretation proves its contractivity under quantum channels. At fixed marginal trace distance $s$, the sharp upper bound is $(s+\sqrt{4s-3s^2})/2$. A pair of commuting three-level states attains it for every $s$. The same family rules out joint convexity of every finite positive power of the metric, including its square.
\end{abstract}

\section{Introduction}
Consider a source shared between two laboratories. One laboratory retains a system $X$ and makes no change. The other may process its share using a quantum channel, with the aim of reproducing a specified pure joint target. If the two states have the same marginal on $X$, a local isometry on the input support suffices. For unequal marginals the achievable error depends on how one compares outputs.

Uhlmann's theorem \cite{uhl,watrous} determines the largest overlap between purifications. For two pure states their trace distance is the square root of one minus their squared overlap. A channel, however, can discard a system and leave a mixed output. In that case maximizing overlap and minimizing trace distance are different optimization problems. For example, for an input with maximally mixed qubit marginal and a target with pure marginal, the least trace distance is $1/2$, whereas the best pure output on a sufficiently large auxiliary gives $1/\sqrt{2}$.

The distinction also arises in extension problems. For purified distance, one can match a prescribed extension of one state with an extension of the other at exactly the marginal distance \cite[Corollary~9]{tcr}. For trace distance this is impossible in general \cite[Remark~4]{fff}. The availability of all extensions by local channels is also standard \cite[Remark~5]{fff}. Neither observation gives the minimum error for a specified pure target. We determine the worst extension cost for a fixed ordered pair of marginals and then optimize it at fixed marginal trace distance. Vacchini, Smirne and Megier \cite[Theorem~1]{vac} characterize global maximizing pairs for distinguishability measures under contractivity and a recovery condition. Our constraint fixes the marginal distance throughout $[0,1]$, including nonorthogonal pairs. We do not assume recovery from equality in data processing.

Ma, Zhang and Chen \cite{ma} introduced a distance obtained by comparing the fidelities of two states with the same variable test state. They evaluated this $T$-metric on qubits and bounded it in general dimension. Section~IV of their preprint reports numerical evidence for contraction under channels and for joint convexity of the square. We prove contraction and give a three-outcome counterexample to the proposed convexity inequality. Throughout, $F$ denotes the \emph{square} of the trace norm of the product of the square roots, as in \cite{ma}. Taking a difference of root fidelities would define another quantity.

Our starting point is an asymmetric conversion task. For a positive optimum, one rank-one test certifies a lower bound against every feasible output and attains equality at a minimizer. This gives the fidelity formula in Theorem~\ref{th:conversion}. We prove data processing by giving the environment of a common channel to the two purifying systems. To obtain a sharp bound, we choose a measurement adapted to the negative term of the fidelity difference \cite{fc,watrous}. A common part decomposition of the resulting \emph{classical} distributions reduces the bound to a three-level calculation. An explicit output and a matching test establish sharpness. We also derive the conversion formula by semidefinite duality and give a direct operator proof of the sharp bound.

\paragraph{Scope and related manuscripts.}
Our contribution is the directed optimum for a specified pure target with mixed outputs allowed, the resulting data-processing statement, the sharp bound at fixed trace distance, and the failure of joint convexity for all finite positive powers. The metric itself is due to Ma, Zhang and Chen \cite{ma}. The availability of extensions and the equal-marginal isometry are background results.

The reconstruction papers \cite{li1,li3} ask when physical assumptions imply the full quantum model. In particular the closed cone of rescaled events alone would not license minimization over all normalized channels. The examples in \cite{li4} use restricted tests and may exhibit a discontinuity at equal marginals. Here the model and the full sets of channels and effects are fixed at the outset. No reconstruction or counterexample is used in the optimization.

\section{The directed conversion problem}
All spaces are finite-dimensional complex Hilbert spaces. Write $\D(X)$ for the density operators on $X$. We work in full complex quantum theory. Pure states are rank-one projectors, all effects $0\le E\le I$ are available, and all completely positive trace-preserving maps are channels. Local equivalence $\mathsf L$ holds. Standalone state--effect statistics determine the linear map since states and effects span the Hermitian spaces. They therefore also determine its action tensored with any identity. We use
\[
 \dt(\rho,\sigma)=\tfrac12\|\rho-\sigma\|_1,\qquad
 F(\rho,\sigma)=\|\sqrt\rho\sqrt\sigma\|_1^2 .
\]
For Hermitian $H$ let $H_+$ be its positive part and put
\begin{equation}\label{eq:test}
 \loss(H)=\Tr H_+=\max_{0\le E\le I}\Tr(EH)
 =\tfrac12(\|H\|_1+\Tr H).
\end{equation}
The projector onto the positive spectral subspace is one maximizer. The choice on the kernel is immaterial. For a difference of normalized states \eqref{eq:test} is precisely the maximum absolute probability difference over binary tests, since the trace vanishes and complementary effects exchange the signs. The adjoint of a channel maps effects to effects, so $\loss$ cannot increase under a channel.

\paragraph{Purifications and quantifiers.}
A purification of $\rho$ is a normalized pure state with retained marginal $\rho$. An extension can be mixed. We use arbitrary finite auxiliary spaces for which the specified purifications exist. All system types, including composites, satisfy exact existence $\mathsf E$ by the spectral decomposition, hence density $\mathsf D$ of the union of pure marginal images. Unitaries already act transitively on pure states, so transitivity of the reversible closure $\mathsf T$ holds. Ordinary comparison $\mathsf C$ asks for a deterministic channel for each ordered pair of purifications with exactly equal first marginal on each doubled type. In quantum theory the Schmidt decomposition also gives such a channel between distinct auxiliaries by extending an isometry on the input support to a channel. The choice can depend on the pair. In the optimization below the two auxiliaries are fixed first and the marginals may differ.

Let $\Psi=\pr{\psi}$ on $XB$ and $\Phi=\pr{\phi}$ on $XC$ have marginals $\rho$ and $\sigma$ on $X$, respectively. For $0<a\le1$ consider
\begin{equation}\label{eq:task}
 \min_{T:B\to C}\loss\!\left(\Phi-a(\id_X\otimes T)(\Psi)\right),
\end{equation}
where the minimum is over deterministic quantum channels, with $\Psi$ the source and $\Phi$ the target. The weight $a$ is a fixed multiplier of a normalized output. In particular the optimization does not allow a filter with success probability depending on the input. At $a=1$ the objective is trace distance. At $a<1$ even a perfect match of normalized states costs $1-a$. Only $a=1$ gives the unweighted operational conversion error. Replacing the physical effects by a restricted family could change \eqref{eq:test} as an operational formula.

\begin{theorem}[Directed conversion formula]\label{th:conversion}
The minimum in \eqref{eq:task} is independent of the chosen purifications and equals
\begin{equation}\label{eq:formula}
 \boxed{\displaystyle L_a(\rho,\sigma)=
 \max_{\tau\in\D(X)}\{F(\sigma,\tau)-aF(\rho,\tau)\}.}
\end{equation}
For $\F_\rho^C=\{\omega\in\D(XC):\Tr_C\omega=\rho\}$ one also has
\begin{equation}\label{eq:worst}
 L_a(\rho,\sigma)=
 \sup_C\ \sup_{\eta\in\F_\sigma^C}
 \min_{\omega\in\F_\rho^C}\loss(\eta-a\omega).
\end{equation}
The supremum ranges over finite-dimensional auxiliary spaces. Any pure target extension attains it. In \eqref{eq:task} the spaces and the ordered pair are fixed before choosing $T$. They need only satisfy $\dim B\ge\operatorname{rank}\rho$ and $\dim C\ge\operatorname{rank}\sigma$. In \eqref{eq:worst} a copy $C=X$ already suffices for attainment.
\end{theorem}

\begin{proof}
\emph{Feasible outputs.}
Every output in \eqref{eq:task} belongs to $\F_\rho^C$ by trace preservation. Conversely, purify $\omega\in\F_\rho^C$ on $XCE$. In a fixed eigenbasis of $\rho$ on its support, the Schmidt expansions of the input and this purification have the same positive coefficients. The map taking the corresponding orthonormal family in $B$ to that in $CE$ is an isometry on the input support $P$. Extend it by zero to $V$ on $B$, so $V^*V=P$. For any $\zeta\in\D(C)$ the channel
\[
 T(Z)=\Tr_E(VZV^*)+\Tr((I-P)Z)\zeta
\]
produces $\omega$. The second term completes the channel outside the support. This construction works for any nonzero output space $C$ at the level of mixed extensions. A specified pure target still requires the rank bound above. The feasible set of extensions is a closed subset of a compact state space, and the construction realizes every minimizer by an actual channel.

\emph{Auxiliary dimensions.}
Adjoining a pure register to the target does not change the minimum. One can append the same register to any feasible output, preserving the objective. Conversely discarding it from a candidate on the enlarged space returns a feasible output and cannot increase \eqref{eq:test}. We may therefore assume $\dim C\ge\dim X$ while proving the value formula. This step avoids asserting the existence of a purification of $\rho$ on the original target space.

\emph{Support function.}
For any unit vector $v$ on $XC$ let $\tau=\Tr_C\pr{v}$. Then
\begin{equation}\label{eq:support}
 \max_{\omega\in\F_\rho^C}\bra{v}\omega\ket{v}=F(\rho,\tau).
\end{equation}
Indeed, the left-hand overlap is $F(\omega,\pr{v})$, bounded above by $F(\rho,\tau)$ by fidelity monotonicity under partial trace. Uhlmann's theorem gives a pure extension attaining equality. Likewise, for fixed $\tau$ we can choose $v$ with $|\langle v|\phi\rangle|^2=F(\sigma,\tau)$. Testing against $\pr{v}$ gives, for every feasible $\omega$,
\[
 \loss(\Phi-a\omega)\ge F(\sigma,\tau)-aF(\rho,\tau).
\]
Minimizing in $\omega$ and maximizing in $\tau$ establishes the lower bound.

\emph{A matching test.}
Choose a minimizer $\omega_*$ by compactness. Set $H_*=\Phi-a\omega_*$. If $\loss(H_*)=0$, then $H_*\le0$ and $\Tr H_*=1-a\ge0$. Thus $a=1$ and $\omega_*=\Phi$, so the formula holds with both sides zero. Otherwise $H_*$ has a single positive eigenvalue and it is simple. Indeed its quadratic form is nonpositive on $\phi^\perp$, which meets every two-dimensional subspace nontrivially.

Let $v$ be a unit eigenvector for this eigenvalue. For any feasible $\omega$, set $K=-a(\omega-\omega_*)$. Along the feasible segment $0\le t\le1$, $H_*+tK$ still has at most one positive eigenvalue, and its largest eigenvalue stays positive near zero. For top unit eigenvectors $v_t$ the variational principle gives
\[
 \bra{v}K\ket{v}
 \le\frac{\loss(H_*+tK)-\loss(H_*)}{t}
 \le\bra{v_t}K\ket{v_t}
 \quad(0<t\text{ sufficiently small}).
\]
Every limit point of $\pr{v_t}$ is $\pr{v}$ by simplicity. The right derivative is therefore $\bra{v}K\ket{v}\ge0$ by minimality. Since $a>0$, $\omega_*$ maximizes $\bra{v}\omega\ket{v}$ over the entire feasible set. With $\tau=\Tr_C\pr{v}$, equation~\eqref{eq:support} now gives
\[
 \loss(H_*)=\bra{v}\Phi\ket{v}-aF(\rho,\tau)
 \le F(\sigma,\tau)-aF(\rho,\tau).
\]
This proves \eqref{eq:formula} without interchanging a minimum and a maximum over pure tests.

\emph{Mixed targets.}
For any extension $\eta$ of $\sigma$, the first part of the proof gives a channel on the purifying side taking a pure target to $\eta$. Applying the same channel to the minimizing output preserves its retained marginal and can only reduce the error. This proves the upper bound in \eqref{eq:worst}. Pure targets give equality.
\end{proof}

\subsection{Independent derivation by semidefinite duality}
We now derive \eqref{eq:formula} without the derivative argument or the support function \eqref{eq:support}. We use only the characterization of feasible outputs and the pure-register enlargement above.

\paragraph{Primal and dual.}
Let $R=\operatorname{supp}\rho$, let $\rho_R$ be the restriction to $R$, and let $W:R\otimes C\hookrightarrow X\otimes C$ be the inclusion. Every feasible $\omega$ has zero expectation on the projection onto $R^\perp\otimes C$. Positivity then forces $\omega=W\Omega W^*$ for $\Omega\ge0$. We keep $\Phi$ on the full space. For every feasible output, $\Phi-a\omega$ has at most one positive eigenvalue by restriction to $\phi^\perp$. Its trace is nonnegative, so its largest eigenvalue equals its positive-part trace even when both vanish. Thus the primal program is
\begin{equation}\label{eq:primal}
 \min_{t\in\mathbb R,\,\Omega\ge0} t
 \quad\text{subject to}\quad
 \Tr_C\Omega=\rho_R,\qquad S=tI_{XC}+aW\Omega W^*-\Phi\ge0.
\end{equation}
With $\langle A,B\rangle=\Tr(AB)$ for Hermitian matrices, the Lagrangian is
\[
 t-\langle Z,S\rangle+\langle Y,\Tr_C\Omega-\rho_R\rangle .
\]
Taking the infimum over free $t$ and positive semidefinite $\Omega$ gives
\begin{equation}\label{eq:dual}
 \begin{aligned}
 &\max_{Z\ge0,\,Y=Y^*} &&\langle\Phi,Z\rangle-\Tr(\rho_R Y)\\
 &\text{subject to} &&\Tr Z=1,\qquad Y\otimes I_C\ge aW^*ZW .
 \end{aligned}
\end{equation}
Here $Z$ acts on $XC$ and $Y$ on $R$. For $c=\dim C$ and $n=\dim X$, strictly feasible points are
\[
 \Omega=\rho_R\otimes I_C/c,\quad t=2,\qquad
 Z=I_{XC}/(nc),\quad Y=2I_R.
\]
Both values are finite. Indeed $\Tr\Omega=1$ and the largest eigenvalue in the primal objective belongs to $[0,1]$. Slater's theorem \cite[Theorem~1.18]{watrous} gives equality and attainment on both sides.

\paragraph{Rank of the optimal test.}
For any feasible pair the gap is
\[
 \Tr(ZS)+\Tr\!\left[\Omega(Y\otimes I_C-aW^*ZW)\right].
\]
Both terms are nonnegative. At optimality $\operatorname{ran} Z\subseteq\ker S$, since the first term is $\|S^{1/2}Z^{1/2}\|_2^2$ in Hilbert--Schmidt norm. If the optimum is positive, $\ker S$ is one-dimensional by the positive eigenvalue count. Thus $Z=\pr{v}$ for a unit vector $v$, even if the primal optimizer is nonunique. If the optimum vanishes, the trace forces $a=1$ and $\Phi=W\Omega W^*$. In that case $Z=\Phi$, $Y=I_R$ is optimal, without any simplicity requirement.

\paragraph{Eliminating the marginal multiplier.}
For fixed $Z=\pr{v}$ write $\tau=\Tr_C Z$ and let $\tau_R$ denote its compression to $R$. Set
\[
 H=\sqrt{\rho_R}\,Y\sqrt{\rho_R},\quad
 w=(\sqrt{\rho_R}\otimes I_C)W^*v,\quad
 D=\Tr_C\pr{w}=\sqrt{\rho_R}\,\tau_R\sqrt{\rho_R}.
\]
The penalty is the minimum of $\Tr H$ subject to $H\otimes I_C\ge a\pr{w}$. For $H>0$, conjugation by $H^{-1/2}\otimes I_C$ makes this constraint equivalent to $a\Tr(DH^{-1})\le1$. By Cauchy--Schwarz,
\[
 m^2:=(\Tr\sqrt D)^2\le \Tr H\,\Tr(DH^{-1}).
\]
Consequently $\Tr H\ge am^2$, also for singular feasible $H$ by adding $\epsilon I_R$ and passing to the limit. If $D=0$, take $H=0$. Otherwise $H=am\sqrt D$ attains the bound. Indeed $w$ lies in $\operatorname{supp}D\otimes C$, where the inverse test holds with equality. The minimum penalty is therefore $aF(\rho,\tau)$. This includes orthogonal supports. The multiplier is recovered as $Y=\rho_R^{-1/2}H\rho_R^{-1/2}$ on $R$, where both inverses exist.

At this stage the dual optimum for the original $C$ is the maximum of $|\langle\phi|v\rangle|^2-aF(\rho,\Tr_C\pr{v})$ over unit vectors on $XC$. In particular the reduced test state has rank at most $c$. We cannot yet maximize over arbitrary states if $c<n$.

When $c<n$, append a pure register $E$ with $c\dim E\ge n$ and use the preceding primal and dual derivation for $CE$. The two primal values are equal by the append-and-discard argument, and both reduced programs satisfy Slater's conditions. Thus it suffices to evaluate the dual for an output space of dimension at least $n$, again denoted by $C$. In coefficient-matrix notation the vectors $v,\phi$ have matrices $\sqrt\tau\,U,\sqrt\sigma\,V$ with $UU^*=VV^*=I_X$ by completing the polar factors. The overlap has modulus $|\Tr(\sqrt\sigma\sqrt\tau\,UV^*)|$. Since $UV^*$ is a contraction and every unitary $Q$ occurs by taking $U=QV$, the maximum modulus at fixed $\tau$ is $\|\sqrt\sigma\sqrt\tau\|_1$. Every $\tau$ occurs. Substitution into \eqref{eq:dual} proves \eqref{eq:formula}, with a maximum attained on the compact state space.

\paragraph{Why the support restriction matters.}
If one keeps $\Omega$ on all of $XC$ and sets $W=I$, the corresponding dual can fail to attain its supremum. Take $X=C=\mathbb C^2$, $a=1$, $\rho=\pr{0}$ and $\phi=(\ket{00}+\ket{11})/\sqrt2$. For the output $\pr{00}$ the difference on $\ket{00},\ket{11}$ is
\[
 \tfrac12\begin{pmatrix}-1&1\\1&1\end{pmatrix}.
\]
Its top unit eigenvector $v=\alpha\ket{00}+\beta\ket{11}$ has $\alpha,\beta>0$. Every feasible output is $\pr{0}\otimes\eta$ and has expectation at most $\alpha^2$ in $v$. This certifies the output's optimality at $1/\sqrt2$. Any attaining full-space dual must have $Z=\pr{v}$ by the gap identity and $Y_{00}=\alpha^2$ by equality of values. Yet $Y\otimes I-Z$ would have a zero diagonal entry at $\ket{00}$ and a nonzero entry $-\alpha\beta$ between $\ket{00}$ and $\ket{11}$, contradicting positivity. For $\epsilon>0$, the feasible choice
\[
 Y=\diag\bigl(\alpha^2+\epsilon,\ \beta^2(\alpha^2+\epsilon)/\epsilon\bigr)
\]
approaches the required value with the same $Z$, as is seen from the two-by-two determinant. This loss of attainment concerns only the unreduced dual.

\section{Data processing and the \texorpdfstring{$T$}{T}-metric}
\begin{corollary}[Contraction under channels]\label{co:dpi}
For every channel $\mathcal N:X\to X'$,
\begin{equation}\label{eq:dpi}
 L_a(\mathcal N(\rho),\mathcal N(\sigma))\le L_a(\rho,\sigma).
\end{equation}
Consequently the $T$-metric of \cite{ma},
\begin{equation}\label{eq:T}
 D_T(\rho,\sigma)=\max_{\tau\in\D(X)}|F(\rho,\tau)-F(\sigma,\tau)|
 =\max\{L_1(\rho,\sigma),L_1(\sigma,\rho)\},
\end{equation}
is contractive under all quantum channels.
\end{corollary}
\begin{proof}
Let $W:X\to X'E$ be an isometric dilation of $\mathcal N$. Applying $W$ to the retained register of both purifications gives purifications of the new states, with auxiliary spaces $EB$ and $EC$. If $T:B\to C$ was optimal before the dilation, then $\id_E\otimes T$ is a candidate for the new task. The resulting difference operator is the isometric image of the old one by $W\otimes I_C$, up to ordering of registers. Its positive eigenvalues are unchanged. Minimizing over all channels from $EB$ to $EC$ and using Theorem~\ref{th:conversion} proves \eqref{eq:dpi}. The equality in \eqref{eq:T} follows by separating the two signs, and contraction follows in both directions.
\end{proof}

Fidelity itself increases under a channel, but this fact alone does not order a difference of two fidelities. The argument works because the same environment is available on both sides of the conversion task. In particular the auxiliary output dimension may change.

\paragraph{An asymmetric qubit example.}
Let $x,y$ be the Bloch vectors of $\rho,\sigma$, and set $b(x)=\sqrt{1-\|x\|^2}$. Then
\begin{equation}\label{eq:qubit}
 L_a(\rho,\sigma)=\tfrac12\left(1-a+
 \sqrt{\|y-ax\|^2+\max\{0,b(y)-ab(x)\}^2}\right).
\end{equation}
Indeed, for a test state with Bloch vector $z$, expanding the square of the sum of two singular values gives $F(\rho,\tau)=\Tr(\rho\tau)+2\sqrt{\det\rho\det\tau}=(1+x\cdot z+b(x)b(z))/2$. Equation~\eqref{eq:formula} maximizes a linear functional on the upper unit hemisphere $(z,b(z))$. A negative last coefficient places the maximum on the equator. Otherwise Cauchy--Schwarz gives the maximum, with the zero functional treated by continuity.

For a pure qubit state $P$ and $\mu=I/2$ this yields
\[
 L_1(P,\mu)=1/\sqrt{2},\qquad L_1(\mu,P)=1/2.
\]
In the latter direction, a pure target has the form $P\otimes Q$ for a pure $Q$. Discarding the auxiliary and preparing $Q$ produces $\mu\otimes Q$, at distance $1/2$. Partial trace already forces that error. Restriction to pure outputs would instead give $\sqrt{1-F(\mu,P)}=1/\sqrt2$ when the output auxiliary admits a purification. Symmetrizing \eqref{eq:qubit} at $a=1$ recovers the qubit expression of \cite{ma}.

\section{Sharp bound at fixed trace distance}
Define, for $0\le s\le1$,
\begin{equation}\label{eq:G}
 G_a(s)=\frac{1-a+as+\sqrt{(1-a+as)^2+4as(1-s)}}{2}.
\end{equation}
\begin{theorem}[Dimension-independent optimum]\label{th:sharp}
If $s=\dt(\rho,\sigma)$, then $L_a(\rho,\sigma)\le G_a(s)$. Equality holds for every $s$ and $0<a\le1$ on the same family of commuting states
\begin{equation}\label{eq:pair}
 \rho_s=\diag(1-s,s,0),\qquad \sigma_s=\diag(1-s,0,s).
\end{equation}
In particular
\begin{equation}\label{eq:bound}
 \boxed{\displaystyle s\le D_T(\rho,\sigma)\le
 G_1(s)=\frac{s+\sqrt{4s-3s^2}}{2}.}
\end{equation}
The upper bound is attained in every fixed dimension at least three.
\end{theorem}

\begin{proof}
\emph{Step 1. A measurement preserving the directed optimum.}
Take a maximizer $\tau$ of \eqref{eq:formula}, which exists by compactness. Choose a projective measurement $\mathcal M$ attaining the fidelity of $\rho$ and $\tau$ \cite{fc,watrous}. We give the construction to cover singular states. For invertible $\rho$ diagonalize
\[
 H=\rho^{-1/2}(\sqrt\rho\,\tau\sqrt\rho)^{1/2}\rho^{-1/2}.
\]
In an orthonormal eigenbasis of $H$ with eigenvalues $h_i$, the outcome probabilities $p_i,t_i$ of $\rho,\tau$ obey $t_i=h_i^2p_i$ since $H\rho H=\tau$. Thus $\sum_i\sqrt{p_it_i}=\Tr(\rho H)=\sqrt{F(\rho,\tau)}$. For singular $\rho$, use $(1-\epsilon)\rho+\epsilon I/\dim X$ and pass to a convergent subsequence of unitaries specifying the bases. Continuity gives equality for the limiting basis even for zero probabilities.

Put $p=\mathcal M(\rho)$, $q=\mathcal M(\sigma)$ and $t=\mathcal M(\tau)$, identifying distributions with diagonal states. Fidelity increases weakly under measurement. Equality is needed only for the term with negative coefficient. Hence
\begin{align*}
 L_a(\rho,\sigma)
 &\le F(q,t)-aF(p,t)\\
 &\le L_a(p,q)\le L_a(\rho,\sigma).
\end{align*}
The last inequality is Corollary~\ref{co:dpi}. The measurement can depend on the ordered pair and on $a$. It need not preserve the trace distance.

\emph{Step 2. A classical reduction.}
Write $u=\TV(p,q)=\tfrac12\sum_i|p_i-q_i|\le s$ and $r_i=\min\{p_i,q_i\}$. The common part $r$ has mass $1-u$. For $0<u<1$ a classical channel with three input symbols and respective output distributions
\[
 \frac{r}{1-u},\qquad \frac{p-r}{u},\qquad \frac{q-r}{u}
\]
sends $\rho_u,\sigma_u$ of \eqref{eq:pair} to $p,q$. At $u=0$ or $1$, set each unused column arbitrarily. This channel is a measurement followed by preparation of diagonal states. Corollary~\ref{co:dpi} gives
\[
 L_a(\rho,\sigma)=L_a(p,q)\le L_a(\rho_u,\sigma_u).
\]
The common part is used only after measurement. Two distinct nonorthogonal pure states have no nonzero positive operator dominated by both, even though their trace distance is below one. A direct use of a common quantum substate of mass $1-s$ would therefore fail.

\emph{Step 3. Matching output and test on three levels.}
For $0\le u\le1$, a target purification vector and an admissible output with source marginal $\rho_u$ are
\[
 \ket{\phi_u}=\sqrt{1-u}\ket{00}+\sqrt u\ket{21},\qquad
 \omega_u=(1-u)\pr{00}+u\pr{11}.
\]
In fact dephasing the auxiliary of $\sqrt{1-u}\ket{00}+\sqrt u\ket{11}$ produces this output. The difference $\pr{\phi_u}-a\omega_u$ is $-au$ on $\ket{11}$, zero on the unused subspace and, on the ordered pair $\ket{00},\ket{21}$, has matrix
\begin{equation}\label{eq:block}
 B_a(u)=
 \begin{pmatrix}
 (1-a)(1-u)&\sqrt{u(1-u)}\\
 \sqrt{u(1-u)}&u
 \end{pmatrix}.
\end{equation}
The trace is $1-a+au$ and the determinant is $-au(1-u)$. Thus the cost of this output equals the larger eigenvalue $G_a(u)$.

Conversely let $(v_0,v_2)$ be a nonnegative real unit eigenvector for the larger eigenvalue. Such a choice is possible by taking entrywise absolute values in the Rayleigh quotient. For $\tau=\diag(v_0^2,0,v_2^2)$,
\[
 F(\sigma_u,\tau)-aF(\rho_u,\tau)
 =(\sqrt{1-u}\,v_0+\sqrt u\,v_2)^2-a(1-u)v_0^2
 =G_a(u).
\]
Equation~\eqref{eq:formula} gives the matching lower bound, including the endpoints. One can also check this lower bound directly. Against the test vector $v_0\ket{00}+v_2\ket{21}$, any feasible output has acceptance at most $(1-u)v_0^2$. Indeed its diagonal entry at $\ket{21}$ is zero by the marginal constraint, hence its entire row and column there vanish by positivity. Its entry at $\ket{00}$ is at most $1-u$.

\emph{Step 4. Return to the original distance.}
The larger root $z=G_a(u)$ of $z^2-(1-a+au)z-au(1-u)=0$ satisfies $z\ge u$ by \eqref{eq:block}. For $0<u<1$,
\[
 G_a'(u)=\frac{a(z+1-2u)}{2z-(1-a+au)}>0,
\]
because $z+1-2u\ge1-u$ and the denominator is the positive eigenvalue gap. Thus $G_a(u)\le G_a(s)$ by continuity. The pair in \eqref{eq:pair} has trace distance $s$ and attains the bound by Step~3. Embedding into larger spaces leaves the value unchanged by \eqref{eq:dpi} applied to the embedding and a channel left inverse. At $a=1$, partial trace of any feasible comparison gives the lower bound $s$ in \eqref{eq:bound}. Apply \eqref{eq:T} for the upper bound.
\end{proof}

\subsection{A direct operator bound for arbitrary dimension}
We give a second proof of the upper bound without using Corollary~\ref{co:dpi} or the measurement reduction. For states $\rho,\tau$,
\begin{equation}\label{eq:var}
 F(\rho,\tau)=\inf_{H>0,\,\Tr(\rho H)=1}\Tr(\tau H^{-1}).
\end{equation}
Indeed, factoring $\sqrt\rho\sqrt\tau=(\sqrt\rho H^{1/2})(H^{-1/2}\sqrt\tau)$ and applying the Schatten norm inequality gives
$F(\rho,\tau)\le\Tr(\rho H)\Tr(\tau H^{-1})$. The product is invariant under positive rescaling of $H$. For positive definite arguments the matrix in Step~1 satisfies $H\rho H=\tau$, and both factors equal $\Tr\sqrt{\sqrt\rho\,\tau\sqrt\rho}$. For singular arguments take this matrix for $\rho+\epsilon I,\tau+\epsilon I$. The product evaluated on the original pair is no larger than on the perturbed pair, whose value converges to $F(\rho,\tau)$. Rescaling to the original normalization proves \eqref{eq:var} without assuming attainment.

Suppose $0<s<1$, set $b=1-s$ and $z=G_a(s)$. The defining quadratic is equivalent to
\begin{equation}\label{eq:identity}
 \frac{b}{z+ab}+\frac{s}{z}=1 .
\end{equation}
For any $H$ in \eqref{eq:var} put $K=(zI+aH^{-1})^{-1}$. The concave function $f(x)=x/(zx+a)$ lies below $1/z$ and below its tangent at $1/b$, namely $c+dx$ with
\[
 c=\frac{z}{(z+ab)^2},\qquad d=\frac{ab^2}{(z+ab)^2}.
\]
Since $K=f(H)$, scalar functional calculus gives $0\le A=(K-cI)_+\le dH$ and $A\le(1/z-c)I$. No commutation of $H$ with either state is needed. Only functions of the same $H$ were compared. In particular no operator monotonicity of the positive-part map is assumed. The scalar tangent estimate can also be checked from
\[
 c+dx-f(x)=\frac{az(1-bx)^2}{(z+ab)^2(zx+a)}\qquad(x>0).
\] Using \eqref{eq:test} and $\Tr(\sigma-\rho)_+=s$ yields
\begin{align*}
 \Tr(\sigma K)&\le c+\Tr(\rho A)+\Tr((\sigma-\rho)A)\\
 &\le c+d+s(1/z-c)=\frac{b}{z+ab}+\frac{s}{z}=1.
\end{align*}
The product inequality applied with $K$ now gives
\[
 F(\sigma,\tau)\le\Tr(\sigma K)\Tr(\tau K^{-1})
 \le z+a\Tr(\tau H^{-1}).
\]
Taking the infimum over $H$ and then the maximum over $\tau$ proves the bound. At $s=0$ the marginals coincide and the optimum is $1-a$. At $s=1$ the bound is immediate from $F\le1$. The output and test in Step~3 attain the bound throughout.

\paragraph{Comparison with pure outputs.}
At $a=1$ and with sufficient auxiliary dimension, the best pure output gives error $\sqrt{1-F(\rho,\sigma)}$. The Fuchs--van de Graaf inequalities \cite{fvdg} bound this by $\sqrt{2s-s^2}$. This bound is attained on \eqref{eq:pair} since the root fidelity is $1-s$. For $0<s<1$ the number $w=\sqrt{2s-s^2}$ strictly exceeds $G_1(s)$, as $w^2-sw-s(1-s)=s(1-w)>0$. Allowing mixed outputs changes the sharp curve even for commuting marginals.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=8.1cm,y=4.55cm,font=\small]
\foreach \t in {0.25,0.5,0.75,1}{
 \draw[black!12] (0,\t)--(1,\t) (\t,0)--(\t,1);
 \node[left] at (0,\t) {\t};
 \node[below] at (\t,0) {\t};
}
\draw[black!65,->] (0,0)--(1.05,0);
\draw[black!65,->] (0,0)--(0,1.08);
\node[below left] at (0,0) {0};
\node[below] at (.5,-.095) {Marginal trace distance $s$};
\node[rotate=90] at (-.145,.5) {Conversion error};
\draw[black!55,densely dotted,thick] (0,0)--(1,1);
\draw[sea,dashed,line width=1pt] plot[domain=0:1,samples=120,variable=\u] ({\u*\u},{\u*sqrt(2-\u*\u)});
\draw[navy,line width=1.35pt] plot[domain=0:1,samples=120,variable=\u] ({\u*\u},{(\u*\u+\u*sqrt(4-3*\u*\u))/2});
\fill[navy] (1/3,2/3) circle (1.9pt);
\node[navy,below right,inner sep=2pt] at (1/3,2/3) {$\left(\frac13,\frac23\right)$};
\draw[sea,dashed,line width=1pt] (1.08,.83)--(1.16,.83);
\node[right] at (1.16,.83) {$\sqrt{2s-s^2}$};
\draw[navy,line width=1.35pt] (1.08,.65)--(1.16,.65);
\node[right] at (1.16,.65) {$G_1(s)$};
\draw[black!55,densely dotted,thick] (1.08,.47)--(1.16,.47);
\node[right] at (1.16,.47) {$s$};
\end{tikzpicture}
\caption{The commuting pair in \eqref{eq:pair} attains both worst-case curves. The dashed curve restricts the output to be pure. The solid curve allows any channel. The dotted line is the lower bound from partial trace. The marked point gives the counterexample for the square.}
\label{fig:curve}
\end{figure}

\section{Failure of joint convexity}
\begin{corollary}[Positive powers]\label{co:convex}
For every finite $b>0$, the function $(\rho,\sigma)\mapsto D_T(\rho,\sigma)^b$ fails to be jointly convex on commuting three-level states.
\end{corollary}
\begin{proof}
The pair $(\rho_s,\sigma_s)$ is the convex combination of its endpoint pairs with weights $1-s$ and $s$. The endpoint distances are zero and one, respectively. Joint convexity would imply $G_1(s)^b\le s$ throughout the interval. For $0<h<1$ the quadratic equation in Step~4 yields
\[
 (1-G_1(1-h))(G_1(1-h)+h)=h^2.
\]
Since $G_1(1-h)\ge1-h$, we have $1-G_1(1-h)\le h^2$. Put $p=\max\{1,b\}$ and take $0<h<1/p$. Bernoulli's inequality gives
\[
 G_1(1-h)^b\ge(1-h^2)^p\ge1-ph^2>1-h,
\]
contradicting the required inequality.
\end{proof}

\paragraph{An exact witness for the square.}
The squared case discussed in \cite[Sec.~IV]{ma} admits a check independent of Theorems~\ref{th:conversion} and~\ref{th:sharp}. Take
\[
 \rho=\diag(2/3,1/3,0),\qquad
 \sigma=\diag(2/3,0,1/3),\qquad
 \tau=\diag(1/3,0,2/3).
\]
For these diagonal states the two root fidelities are $\sqrt2/3$ and $2\sqrt2/3$. Thus $F(\rho,\tau)=2/9$ and $F(\sigma,\tau)=8/9$. Testing with this single $\tau$ gives
\[
 D_T(\rho,\sigma)^2\ge (8/9-2/9)^2=4/9>1/3 .
\]
The right side of the proposed convexity inequality is $1/3$ because the pair is the $s=1/3$ mixture above. Theorem~\ref{th:sharp} further shows that the lower estimate $4/9$ is exact.

\section{Discussion}
The pure target is used in a specific way. Subtracting a positive operator from a rank-one projector leaves at most one positive direction. When the optimum is positive, this direction supplies a single test state at an optimal output, which makes the conversion cost a difference of squared fidelities. For a prescribed mixed target the positive subspace can have higher rank. Equation~\eqref{eq:worst} controls the worst target and does not assert equality for each mixed extension.

\paragraph{Equal and nearby marginals.}
For $\rho=\sigma$, \eqref{eq:formula} gives $L_a=1-a$. At $a=1$ the minimum is attained at zero. With a common auxiliary the Schmidt families can be completed to two orthonormal bases, yielding a unitary converter. This is an existence statement. A replacement channel can also map one product purification to another while erasing its input. For unequal auxiliary dimensions no reversible identification is required.

For marginal distance at most $t\in[0,1]$, Theorem~\ref{th:sharp} and monotonicity give $L_1\le G_1(t)$ for every source and target auxiliary size, with $G_1(t)\to0$ as $t\downarrow0$. The estimate holds before taking any supremum over auxiliary sizes. Its use outside the matrix setting would require justification of both the full binary tests and the feasible output set. Exact comparison of pure extensions at equality alone supplies neither justification.

In the operational notation of \cite{li4}, $c(\Psi,\Phi)=L_1(\rho,\sigma)$ in the full matrix model. Thus for each fixed retained $X$ the supremum $m_X(t)$ over all eligible sources and targets obeys $m_X(t)\le G_1(t)$. This identifies the common task at unit weight. The absolute fidelity difference in \eqref{eq:T} instead combines both orders of that task.

The fixed weight in \eqref{eq:task} must also be distinguished from a trace-nonincreasing branch with prescribed average success. Such a branch can change the conditional marginal on $X$. For instance, from a maximally entangled qubit pair a projection onto $\ket{0}$ on the auxiliary gives $\ket{00}$ with probability $1/2$. Its subnormalized output has marginal $\pr{0}/2$ rather than $I/4$. That output lies outside the scaled set used here.

The measurement in Theorem~\ref{th:sharp} explains why a noncommuting optimization has commuting extremizers. It preserves the directed cost for the chosen ordered pair. A three-outcome classical experiment can then reproduce the measurement statistics of both states. This reduction, together with the explicit output in \eqref{eq:block}, separates the trace-distance cost of local conversion from the pure-output overlap problem. It also shows why channel contraction and joint convexity of a power of $D_T$ give different answers.

\paragraph{Funding.}
This work was supported by the National Natural Science Foundation of China (Grant No.~12571003).


\begin{thebibliography}{99}
\small
\bibitem{uhl}
A. Uhlmann, The \emph{transition probability} in the state space of a $^*$-algebra,
\emph{Rep. Math. Phys.} \textbf{9}, 273--279 (1976).
\href{https://doi.org/10.1016/0034-4877(76)90060-4}{doi:10.1016/0034-4877(76)90060-4}.
\bibitem{watrous}
J. Watrous, \emph{The Theory of Quantum Information}, Cambridge University Press (2018), Theorems~1.18, 3.22 and~3.24. The fidelity in that text is the square root of $F$ used here.
\bibitem{tcr}
M. Tomamichel, R. Colbeck, and R. Renner, Duality between smooth min- and max-entropies, \emph{IEEE Trans. Inf. Theory} \textbf{56}, 4674--4681 (2010). See Corollary~9 of \href{https://arxiv.org/abs/0907.5238}{arXiv:0907.5238}.
\bibitem{fff}
K. Fang, H. Fawzi, and O. Fawzi, Uhlmann's theorem for measured divergences,
\href{https://arxiv.org/abs/2502.07745v2}{arXiv:2502.07745v2} (2026).
\bibitem{vac}
B. Vacchini, A. Smirne, and N. Megier, Classical pair of states as optimal pair for quantum distinguishability quantifiers, \href{https://arxiv.org/abs/2506.02575}{arXiv:2506.02575} (2025).

\bibitem{ma}
Z. Ma, F.-L. Zhang, and J.-L. Chen, Fidelity induced distance measures for quantum states, \emph{Phys. Lett. A} \textbf{373}, 3407--3409 (2009).
\href{https://doi.org/10.1016/j.physleta.2009.07.042}{doi:10.1016/j.physleta.2009.07.042}.
See Sec.~IV of \href{https://arxiv.org/abs/0808.0984v3}{arXiv:0808.0984v3}.
\bibitem{fc}
C. A. Fuchs and C. M. Caves, Mathematical techniques for quantum communication theory, \emph{Open Syst. Inf. Dyn.} \textbf{3}, 345--356 (1995).
\href{https://arxiv.org/abs/quant-ph/9604001}{arXiv:quant-ph/9604001}.
\bibitem{fvdg}
C. A. Fuchs and J. van de Graaf, Cryptographic distinguishability measures for quantum-mechanical states, \emph{IEEE Trans. Inf. Theory} \textbf{45}, 1216--1227 (1999).
\href{https://arxiv.org/abs/quant-ph/9712042}{arXiv:quant-ph/9712042}.
\bibitem{li1} Y. Li, \emph{Quantum Reconstruction from Ordinary Purification Convertibility}, QR-01, version~6, companion manuscript.
\bibitem{li3} Y. Li, \emph{Quantum Reconstruction from Dense Purification and Pure-State Transitivity}, QR-03, version~1.4, companion manuscript.
\bibitem{li4} Y. Li, \emph{Dense Purification and the Limits of Quantum Reconstruction}, QR-04, version~5, companion manuscript.

\end{thebibliography}
\end{document}